\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[letterpaper,hmargin=1.05in,top=.85in,bottom=.9in]{geometry}
\usepackage{xcolor}
\definecolor{linkblue}{HTML}{14568C}
\usepackage[colorlinks=true,allcolors=linkblue]{hyperref}
\hypersetup{pdftitle={Letac's dice conjecture holds if either die has totally real probabilities},
 pdfauthor={twinheterodox},pdfsubject={Uniform sums of independent integer-valued dice}}
\pdftrailerid{}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\DeclareMathOperator{\Nm}{Norm}
\title{\vspace{-1.8em}Letac's dice conjecture holds\\
if either die has totally real probabilities}
\author{twinheterodox\\[-1pt]{\small Prepared with Codex}}
\date{\small December 8, 2026}
\begin{document}
\maketitle

\begin{abstract}
Letac conjectured that if two independent dice with integer labels give
each attainable sum the same probability, then both dice must be fair.
We prove the conjecture when every label probability on either die is
an algebraic number all of whose conjugates are real. Thus any
counterexample requires a probability with a nonreal conjugate on
each die. This rules out the golden-ratio weights left open
in~\cite[Theorem~2]{values}. We also prove that any counterexample must
have more distinct label differences than label sums, with no restriction on how many
pairs give the same sum.
\end{abstract}

\section{Can irrational probabilities make every sum equally likely?}\label{sec:intro}
Roll two independent dice, each with finitely many distinct integer
labels. The least sum comes from just one pair. Could two less likely
pairs match its probability at another sum? Could every attainable sum
be equally likely this way?
Letac conjectured that equally likely sums force both dice to be
\emph{fair}, meaning that all labels on each die are equally likely.
Krasner and Ranulac settled the case of consecutive attainable sums
in 1937~\cite[pp.~397--399]{kr}. Ghidelli traces the question for
arbitrary finite sets of labels to Letac around 1969~\cite[\S1]{ghidelli}.

Write each label probability as a fraction of the largest on its own
die, and call this ratio its \emph{weight}. By independence a pair's
weight is the product of its two label weights.
For the reciprocal golden ratio \(a=(\sqrt5-1)/2\), the identity
\(a+a^2=1\) lets two pairs of weights \(a\) and \(a^2\) match one
pair of most likely labels exactly. Earlier work on a die with just
one label below its maximum left open whether the weights \(\{1,a\}\)
on that die and \(\{1,a,a^2,a^3\}\) on the other can make \emph{all}
their sums equally likely~\cite[Theorem~2]{values}.

A real algebraic number is \emph{totally real} if every root of its
minimal polynomial over \(\Q\) is real. The other root of
\(x^2+x-1\) is \(-(1+\sqrt5)/2\), so \(a\) is totally real.
The same holds for every element of \(\Q(\sqrt5)\).

\begin{theorem}\label{thm:main}
Let \(X,Y\) be independent dice with finite integer supports. If
\(X+Y\) is uniform on its support and all positive label probabilities
on either \(X\) or \(Y\) are totally real, then both dice are fair.
\end{theorem}

There is no bound on the number of labels or the number of pairs giving a sum.
Under uniformity all probabilities are algebraic (Section~\ref{sec:trace}).
Thus an unfair pair with a uniform sum requires a probability with a
nonreal conjugate on \emph{each} die.

\begin{corollary}\label{cor:gold}
No choice of integer labels with relative weights \(\{1,a\}\) and
\(\{1,a,a^2,a^3\}\), respectively, gives equally likely sums.
If exactly one label on the first die has probability
below its maximum, equally likely sums require the second die to have
at least four distinct probabilities below its own maximum.
\end{corollary}
\begin{proof}
With weights \(1,a\) on the first die, division by the sum of its
weights puts all its probabilities in \(\Q(\sqrt5)\), whatever the
multiplicities. The die is unfair, so Theorem~\ref{thm:main} excludes
a uniform sum. For the second assertion, the earlier theorem
\cite[Theorem~2]{values} requires at least three distinct probabilities
below the maximum on the second die. With exactly three it forces the
two weight sets just excluded. Thus the second die would need at least
five distinct positive probabilities in all.
\end{proof}

To prove Theorem~\ref{thm:main}, we first show that an unfair pair with a
uniform sum would need more distinct differences than sums. Group the
label pairs by their difference and add the weights in each group. When
the probabilities on one die are totally real, the conjugates of each
group's total weight have mean square at least one. These mean squares
add up to the number of attainable sums, so there can be no more
differences than sums. Section~\ref{sec:progressions} obtains this
inequality from a condition on the labels alone.

\section{An unfair pair would need more differences than sums}\label{sec:count}
Let \(S,T\) be the sets of labels of positive probability for \(X,Y\).
Write \(S+T=\{i+j:i\in S,\ j\in T\}\) and
\(S-T=\{i-j:i\in S,\ j\in T\}\). Each total or difference is counted
once in the size of its set, however many pairs represent it.

\begin{theorem}\label{thm:count}
If \(X+Y\) is uniform on \(S+T\) and at least one die is unfair, then
\[
                         |S-T|>|S+T|.
\]
\end{theorem}

An earlier result allowed at most two pairs per sum~\cite[Theorem~3]{values}.
Counting each pair with its product weight allows any number of representations.

\begin{proof}[Proof of Theorem~\ref{thm:count}]
Translate the least labels to 0. Write \(a_i,b_j\) for the weights,
with zero at missing labels. By independence each pair probability is
proportional to \(a_i b_j\), with the same factor for all pairs. The least
sum has just one pair, of weight at most~1, and some sum contains a pair
of weight~1. Uniformity therefore gives every attainable sum total
weight~1. The least and greatest sums each have a unique pair, so both
dice have weight~1 at both ends. In particular \(a_0=b_0=1\).

Put \(N=|S+T|\) and let \(d_w=\sum_{i-j=w}a_i b_j\) be the total
weight at difference \(w\). Summing all pair weights by sums or by
differences gives \(\sum_w d_w=N\). In two representations \(i+j=i'+j'\),
swap \(j,j'\) to get \(i-j'=i'-j\). The swap preserves the product of
the four weights and is its own inverse. This gives the weighted additive
energy identity~\cite[Definition~2.8 and Lemma~2.9]{tv},
\begin{equation}\label{eq:energy}
  \sum_{w\in S-T} d_w^2
   =\sum_{s\in S+T}\biggl(\sum_{i+j=s}a_i b_j\biggr)^2
   =N .
\end{equation}
Since \(\sum_w d_w=N=|S+T|\), expanding the squares gives
\[
       |S-T|-|S+T|=\sum_{w\in S-T}(d_w-1)^2.
\]
Thus there are at least as many differences as sums. To interpret
equality, reverse the second die's labels, moving each weight \(b_j\)
to \(n-j\), where \(n=\max T\). Since \(i+(n-j)=n+(i-j)\), the
reflected sum \(n+w\) has total weight \(d_w\). The counts agree
precisely when every reflected sum also has weight~1.

Assume the counts agree and some weight is strictly between 0 and 1.
Call such a weight fractional. At the first index \(f\) where either
die has a fractional weight, every contribution to sum \(f\) except
\(a_f\) and \(b_f\) is an integer. Since the total is~1, both must
be fractional. Thus the two dice have the same first fractional
index~\cite[\S4]{yu}.

The first die still has first fractional index \(f\) after the second
die is reversed. Applying the same observation to the reflected pair
gives \(b_{n-f}>0\). Return to the original sum at \(n\).
The pair \((0,n)\) already supplies weight~1, and the distinct pair
\((f,n-f)\) supplies positive weight. This contradicts uniformity.
\end{proof}

For instance, if \(T=n-T\) then \(S-T=(S+T)-n\), so the two
cardinalities agree. Theorem~\ref{thm:count} thus recovers fairness
when either die has a symmetric set of labels,
as proved by Hasanbegovi\'c~\cite[Theorem~3]{hasan}. The final
comparison at sum \(n\) in the proof above is the endpoint argument
from that theorem.

\section{Why real conjugates force fairness}\label{sec:trace}
Theorem~\ref{thm:count} reduces the problem to proving
\(|S-T|\le N\), where \(N=|S+T|\). We need an arithmetic property
of the weights. With the least labels translated to zero, every
attainable sum has weight~1 and both greatest labels have weight~1.
In the polynomial formulation~\cite[\S1]{ghidelli} this gives
\begin{equation}\label{eq:product}
 A(x)B(x)=\sum_{s\in S+T}x^s,\qquad
 A(x)=\sum_{i\in S}a_i x^i,\quad B(x)=\sum_{j\in T}b_j x^j .
\end{equation}
The factors are monic. Their roots are roots of the monic integer
polynomial on the right, and their coefficients are signed elementary
symmetric functions of those roots. Thus all weights are algebraic
integers~\cite[\S4]{yu}. The actual probabilities are algebraic as
well, since on each die they are the weights divided by their sum.

For rational probabilities on one die its positive weights must be
rational integers in \((0,1]\), hence all~1. The first-index argument
in Theorem~\ref{thm:count} then gives fairness on the other die too.
For the golden-ratio weight \(a\), one has \(a^2<1\), but the mean
of the squares of its two conjugates is \(3/2\). We apply this averaging to the
difference weights \(d_w\), whose squares sum to \(N\) by~\eqref{eq:energy}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Interchange the dice if necessary so that the probabilities on the
first die are totally real. The number field \(K\) they generate is
totally real, since each embedding sends every generator to a real
conjugate. The weights of the first die are in \(K\).
Dividing the polynomial on the right of~\eqref{eq:product} by
\(A\in K[x]\) shows that \(B\in K[x]\) too. In particular, each
\(d_w\) is an algebraic integer in \(K\), and it is nonzero because
all the pairs giving \(w\) have positive weights.

Let \(h=[K:\Q]\). The \(h\) numbers \(\sigma(d_w)^2\), one for each
embedding \(\sigma:K\hookrightarrow\R\), are positive. Their product
is the square of the field norm of \(d_w\). That norm is a nonzero
integer, so the arithmetic--geometric mean inequality gives
\begin{equation}\label{eq:trace}
   \frac{1}{h}\sum_{\sigma}\sigma(d_w)^2
       \ \ge\ \bigl|\Nm_{K/\Q}(d_w)\bigr|^{2/h}\ \ge\ 1 .
\end{equation}
For each \(\sigma\), applying \(\sigma\) to~\eqref{eq:energy} gives
\(\sum_w \sigma(d_w)^2=N\). Summing~\eqref{eq:trace} over the
differences therefore gives \(|S-T|\le N\). By
Theorem~\ref{thm:count}, both dice are fair.
\end{proof}

In fact it suffices that the normalized difference weights \(d_w\)
are totally real. One then averages in the field they generate.
The theorem also recovers the consecutive-sums result of Krasner
and Ranulac~\cite{kr}. In that case the product in~\eqref{eq:product}
is \(1+x+\cdots+x^{N-1}\), so every root is an \(N\)th root of
unity. The real coefficients of its monic factors therefore lie in
the totally real subfield of the \(N\)th cyclotomic field.

The trace estimate can fail in degree three.
The real root \(u\in(0,1)\) of \(x^3+x-1\) is an algebraic integer.
The polynomial is irreducible over \(\Q\) by the rational root test,
and its derivative is positive on \(\R\), so its other two roots
are nonreal. The three roots have sum~0 and their pairwise products
have sum~1. Thus their squares sum to \(0^2-2=-2\).
This trace argument leaves open the case of a cubic field with one
real embedding and a nonreal conjugate pair.

\section{A condition on the labels alone}\label{sec:progressions}
The first labels representing a difference \(w\) form \(I_w=S\cap(T+w)\).
If \(I_0=\{0,2,4\}\), crossing \((0,0)\) and \((4,4)\) gives
\((0,4)\) and \((4,0)\), both of sum~4. The pair \((2,2)\) lies
between them in first-label order. Equal spacing supplies such an
intervening pair for every nonconsecutive pair of representations.

\begin{proposition}\label{prop:ap}
Let \(S,T\) be nonempty finite sets of integers. If every nonempty
\(S\cap(T+w)\) is an arithmetic progression, then \(|S-T|\le|S+T|\).
Consequently, a uniform sum of independent dice on these supports
forces both dice to be fair, for arbitrary label probabilities.
\end{proposition}
\begin{proof}
In each sum or difference, order the representing pairs by their
first label. Among \(r\ge1\) representations there are
\(e(r)=\binom r2-(r-1)\) unordered pairs that are nonconsecutive.
Write \(r_-(w)\) and \(r_+(s)\) for the numbers of representations
of a difference and of a sum. Crossing counts unordered pairs equally
on both sides, as in~\cite[proof of Theorem~3, (8)]{values}. Also
\(\sum_w r_-(w)=\sum_s r_+(s)=|S||T|\). Hence
\[
 |S-T|-|S+T|=\sum_{w\in S-T} e(r_-(w))-\sum_{s\in S+T} e(r_+(s)).
\]
Fix \(w\) and list \(I_w=\{x_1<\cdots<x_r\}\). Take
\(p<q\) with \(q\ge p+2\). Crossing the pairs at \(x_p,x_q\)
gives two representations of \(s=x_p+x_q-w\). Since the \(x_i\)
are equally spaced, \(x_{p+1}+x_{q-1}=x_p+x_q\). Thus
\((x_{p+1},x_{q-1}-w)\) represents \(s\) and its first label is
strictly between \(x_p\) and \(x_q\). Crossing is injective, so
the first sum of nonconsecutive-pair counts is at most the second.
The fairness assertion now follows from Theorem~\ref{thm:count}.
\end{proof}

Each progression may have its own step. If every difference has at most
two representations, uniform sums force fairness. If each has at most
three, it suffices that the first labels of every triple be equally spaced.

\section*{Verification}
Two collaborating Codex sessions reviewed the proofs and exposition of
the December 8, 2026 draft. From the paper directory, \texttt{python3
checks/verify.py} verifies the weighted identity on all 4,096 ordered
pairs of subsets of \(\{0,\ldots,6\}\) containing zero, and the inequality
of Proposition~\ref{prop:ap} on all 2,067 qualifying pairs. An independent
audit checked all four proofs and extended the enumeration through label~8
(65,536 ordered pairs).

\end{document}